\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.10in,top=.93in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,enumitem,booktabs,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Variation of the coefficients of a rational Lambert sum},
 pdfsubject={Necessary conditions for a counterexample to Erdős problem 257}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Ftwo}{\mathbb F_2}

\newcommand{\mass}{\mathcal H}
\begin{document}
\begin{center}
{\fontsize{16.5}{20}\selectfont\bfseries Variation of the coefficients of a rational Lambert sum\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}
\begin{abstract}
Let \(b\ge2\) be an integer and \(f\) a bounded sequence of nonnegative
integers with infinite support. Suppose that \(\sum_{n\ge1} f(n)/(b^n-1)\) is rational.
We prove that for some \(\delta>0\) and every sufficiently large \(X\),
each integer \(1\le h\le X^\delta\) gives at least \(X^\delta\) changes
\(f(n+h)\ne f(n)\) with \(n+h\le X\).
For all but a bounded number of primes \(p\le X^\delta\), we prove
that \(f(pn)-f(n)\) is nonzero at least \(X^\delta\) times and itself
changes at least \(X^\delta\) times under every such shift, with all
arguments at most \(X\). Thus a counterexample to Erd\H{o}s problem 257
must change membership frequently under both translation and multiplication.
For \(b=2\) and \(f\) taking values zero and one, we also give a finite
coloring of all but finitely many primes. Each color has a common
sequence \(Y\to\infty\) along which, for every fixed \(Q>1\) whose prime
divisors have that color, \(Y^{1-o(1)}\) integers \(n\le Y/Q\) have
\(\sum_{d\mid Q,\ (d,Q/d)=1} f(nd)\) odd.
\end{abstract}

\section{How often must a selection change?}\label{sec:start}

Erd\H{o}s and Graham asked whether
\[
                 \sum_{n\in A}\frac1{2^n-1}
\]
is irrational for every infinite set \(A\) of positive integers
\cite[p.~62, (iii)]{EG}, \cite[p.~105]{E88}. This is Erd\H{o}s problem~257~\cite{Bloom}.
Consider the following selection. Take two consecutive integers, skip
two, take four, skip four, take four, skip four, and continue.
At stage \(j\) we take \(2^j\) integers and skip \(2^j\) integers,
repeating this pair \(j\) times.
The set has density one half. At the end of each pair exactly half
the integers so far have been taken, and a pair in stage \(j\) has
length \(O(1/j)\) times the length of the preceding stages.
Yet the decision to take or skip changes only \(O((\log X)^2)\) times
through \(X\). We prove that this alone forces irrationality.

For a fixed integer \(b\ge2\), put
\[
     L_b(f)=\sum_{n\ge1}\frac{f(n)}{b^n-1},\qquad
     \Delta_h f(n)=f(n+h)-f(n),\qquad D_q f(n)=f(qn)-f(n).
\]
Throughout, \(0\le f(n)\le C\) is integral and its support is infinite.
In particular \(A\) is infinite whenever \(f=\ind_A\).
Write \(v_p(n)\) for the exponent of a prime \(p\) in \(n\).

\begin{theorem}\label{th:main}
Suppose \(L_b(f)\in\Q\). There are \(\delta>0\) and an integer \(B\)
such that at every sufficiently large \(X\) the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=3pt]
\item For every integer \(1\le h\le X^\delta\),
\[
       \#\{n>X^\delta:n+h\le X,\ \Delta_h f(n)\ne0\}\ge X^\delta .
\]
\item With at most \(B\) exceptional primes \(p\le X^\delta\), for
every \(q=p^r\le X^\delta\), \(r\ge1\), we have
\[
 \#\{n>X^\delta: qn\le X,\ v_p(n)<(b-1)r,\ D_q f(n)\ne0\}
       \ge X^\delta .
\]
\item Outside the same exceptions, for every such \(q\) and every
integer \(1\le h\le X^\delta\),
\[
  \#\{n>X^\delta:q(n+h)\le X,\ \Delta_h D_q f(n)\ne0\}
        \ge X^\delta .
\]
\end{enumerate}
\end{theorem}

The exceptional primes may change with \(X\). At a given \(X\) they are
chosen once for all the powers and shifts. For \(b=2\) and \(r=1\),
part~(ii) counts changes on introducing a prime \emph{for the first time}.
Part~(iii) compares two changes,
\[
             f(qn)-f(n)\quad\hbox{and}\quad f(qn+qh)-f(n+h).
\]
There is no restriction on \(v_p(n)\) in this comparison.

For fixed powers we also locate the changes in part~(ii).
For all but finitely many primes \(p\), every fixed power \(q=p^r\)
gives \(X^{1-o(1)}\) changes along some sequence of cutoffs,
possibly depending on \(q\) (Section~\ref{sec:fixed}).

For example, suppose that multiplying by any prime on some infinite list
leaves membership in \(A\) unchanged, with arbitrary decisions on the
integers free of those primes. The sum is irrational even if the primes on
the list grow arbitrarily fast. Indeed, choose \(B+1\) of them and let
\(X\) grow. Part~(ii) still gives a contradiction if the number of
exceptions through \(X\) at each fixed prime is \(O_{p,\eps}(X^\eps)\)
for every \(\eps>0\). Part~(iii) allows the differences themselves to
be frequent, provided they repeat with some period depending on the prime,
apart from \(O_{p,\eps}(X^\eps)\) failures for every \(\eps>0\).

\subsection{When every fixed shift gives many changes}

In the opening example the shift \(h=1\) suffices. What do we gain
by letting \(h\) grow with \(X\)?

Put \(X_0=0\) and \(X_j=2^{j!}\) for \(j\ge1\). On each interval
\((X_{j-1},X_j]\) start afresh. Take \(j\) integers, skip \(j\), and
repeat, cutting off the last run at the endpoint. Through
\(X_4=16\,777\,216\), shifting by one gives \(4\,194\,309\) changes.
Shifting by eight gives just \(38\) (see \texttt{checks/check.py} in
the verification archive). Indeed, every starting position beyond
\(X_3=64\) agrees with its translate by eight whenever both lie in
the fourth stage.

In general, at \(X=X_j\) the shift \(2j\) gives at most
\(X_{j-1}=X_j^{1/j}\) changes for \(j\ge2\).
Both \(2j\) and this bound are smaller than \(X_j^\delta\) for every
fixed \(\delta>0\) once \(j\) is large enough. Theorem~\ref{th:main}(i)
therefore proves irrationality at every integer base \(b\ge2\).

Yet every fixed shift \(h\ge1\) gives \(X^{1-o(1)}\) changes through
\(X\). To see this, let \(X_{j-1}<X\le X_j\) and \(j>h+1\).
In either of the last two stages, each complete period of starting
positions whose translates stay in that stage through \(X\) gives
exactly \(2h\) changes, one for each of the last \(h\) positions of
each run. Such periods cover \(X-X_{j-2}-O(j)\) positions. Since
\(X_{j-2}=o(X)\) and \(j=X^{o(1)}\), this gives \(\gg_h X/j\)
changes. The set again has density one half, since incomplete
periods contribute a total discrepancy of only \(O(j^2)\).

\subsection{Earlier criteria}

Luca and Tachiya proved irrationality for every nonzero periodic
integer sequence, including signed sequences
\cite[Theorem~1.1]{LT}, \cite[Theorem~A]{LTR}. Finite modifications
change a Lambert sum by a rational number. Theorem~\ref{th:main}(i)
allows the proposed period to grow with \(X\), and permits many changes
of pattern between intervals. Our proof uses nonnegativity to detect an extra
divisor in Section~\ref{sec:signal}. With signed coefficients even
exact cancellation is possible, as \(L_b(\mu)=1/b\) for the
M\"obius function by summing over divisors.

By our earlier Theorem~1 in \cite{Mass}, rationality requires
\(\sum_{n\le X,\,f(n)\ne0}1/n\gg\log\log X/\log\log\log X\)
at all large \(X\). Both examples of density one half have reciprocal mass
\((\tfrac12+o(1))\log X\) by partial summation. More generally, every
set of positive density lies outside the direct support criteria of
Cook \cite[Theorems 1.2, 3.1 and 4.1]{Cook} and Ringer
\cite[Theorem~9.6]{Ringer} considered here. Indeed, Ringer's condition
(9.2) forces the upper density of integers divisible by some selected
\(d>R\) to tend to zero with \(R\). The indicator of this event is at
most any positive power of the number of such divisors.
For the cover part of Cook's criterion the same conclusion follows by
summing the mean bounds for the covering sets in the tail of the cover.
Explicitly, each finite set has an indicator of divisibility majorized
by \(\sum_{d\mid n}c_d\), with \(c_d\ge0\), and the costs
\(\sum c_d/d\) are summable over the cover. The weighted part has
density zero too. For each bounded value of the part supported on the
fixed finite prime list, the selected integers have convergent reciprocal
sum. The upper density on which that part exceeds \(H\) is at most
\(\sum_{u>H}1/u\) over integers supported on the list, which tends to
zero by a finite Euler product.

\subsection{Several primes at once}\label{sec:blocks}

For a finite set \(U\) of primes, choose powers \(q_p=p^{r_p}\) with
\(r_p\ge1\), and write
\[
       Q_S=\prod_{p\in S} q_p,\qquad
       D_U f(n)=\sum_{S\subseteq U}(-1)^{|U|-|S|}f(nQ_S).
\]
Thus \(D_U\) is the composition of the commuting operators \(D_{q_p}\),
and \(D_\varnothing f=f\). We call \(U\) with these powers a block.
The largest argument in the sum is \(nQ_U\).

\begin{theorem}\label{th:blocks}
Suppose \(L_b(f)\in\Q\). There are \(B,P_0,\delta>0\), with \(B\) integral,
such that at every sufficiently large \(X\) the following hold for any
\(B+1\) pairwise disjoint blocks of primes greater than \(P_0\)
with \(Q_U\le X^\delta\) in each block. In (i) all blocks must be
nonempty. In (ii) the empty block may occur any number of times.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=4pt]
\item Some block gives at least \(X^\delta\) integers \(n>X^\delta\)
with \(nQ_U\le X\), \(D_U f(n)\ne0\) and
\(v_p(n)<(b-1)r_p\) for every \(p\in U\).
\item Some block gives, for \emph{every} \(1\le h\le X^\delta\),
at least \(X^\delta\) integers \(n>X^\delta\) with
\((n+h)Q_U\le X\) and \(\Delta_h D_U f(n)\ne0\).
\end{enumerate}
The two blocks found can differ.
\end{theorem}

Take all blocks empty in (ii) for the additive assertion.
For the other assertions of Theorem~\ref{th:main}, choose a failing
power at each failing prime and use singleton blocks. Count the primes
through \(P_0\) and both sets of exceptions in the final bound.
There is no separate bound on the number of primes per block.

\subsection{Parity on products of primes}

Suppose \(f=\ind_A\). If \(n,npq\in A\) and \(np,nq\notin A\)
for two distinct primes \(p,q\), the alternating sum is two.
Can we force an \emph{odd} number of members in such a rectangle?
More generally, call the \(2^{|U|}\) integers \(nQ_S,\ S\subseteq U\),
the corners of a cube with base \(n\). Write
\[
    C_X(U)=\#\left\{n:nQ_U\le X,\quad
             \sum_{S\subseteq U}\ind_A(nQ_S)\equiv1\pmod2\right\}.
\]
The powers in \(C_X(U)\) are part of the choice of \(U\).
For example, with powers \(p^2,q\) the corners are \(n,np^2,nq,np^2q\).
In general \(Q_S\) runs through the divisors \(d\) of \(Q_U\)
with \((d,Q_U/d)=1\), since each prime power is either taken whole
or omitted.

\begin{theorem}\label{th:colour}
Suppose \(L_2(\ind_A)\in\Q\). There are \(\theta>0\) and a bound on
the number of colors with the following property. From any unbounded
sequence of cutoffs one can extract \(X_i\to\infty\), discard finitely
many primes and color the remaining primes so that for each color \(c\)
there are scales \(X_i^\theta\le Y_{i,c}\le X_i\) for which
\begin{equation}\label{eq:colour}
                      C_{Y_{i,c}}(U)=Y_{i,c}^{1-o(1)}
\end{equation}
for every fixed nonempty finite set \(U\) in that color and every fixed
choice of powers. At \(X_i\) each such test eventually has at least
\(X_i^{\theta/2}\) successful bases \(n>X_i^\theta\).

For any one prescribed assignment \(p\mapsto r_p\) we can require both
conclusions also with \(v_p(n)<r_p\) for all \(p\in U\) for that assignment,
allowing a refinement of the coloring and separate intermediate scales.
\end{theorem}

The choice of the scales precedes the choice of the finite test within
each color. The rate in~\eqref{eq:colour} may depend on that test.
In particular any infinite list of primes contains an infinite sublist
on which one sequence works at every fixed order.

\begin{corollary}\label{cor:period}
Suppose that for infinitely many primes \(p\) there is an \(r_p\ge1\)
such that the indicator of disagreement between \(n\in A\) and
\(p^{r_p}n\in A\) agrees with a periodic sequence apart from
\(O_p(X^{1-\eps_p})\) exceptions through \(X\), for some \(\eps_p>0\).
Then \(L_2(\ind_A)\) is irrational.
\end{corollary}
\begin{proof}
Otherwise fix \(p\) in an infinite monochromatic sublist and let \(l\)
be the period. Choose a different prime \(q>l\) in that sublist and
take \(s\ge1\) with \(q^s\equiv1\bmod l\). The two disagreement bits
at \(n\) and \(q^s n\) agree except at \(O_{p,q,s}(X^{1-\eps_p})\) inputs
through \(X\), since both maps are injective. Their sum modulo two is
the parity for the rectangle with sides \(p^{r_p},q^s\).
This contradicts~\eqref{eq:colour}.
\end{proof}

\paragraph{Selecting integers by pairs of primes.}
Mark any collection of unordered pairs of distinct primes. Select \(n\)
if it contains an odd number of marked pairs, counting each pair once
whenever both primes divide \(n\). Every infinite selection obtained
this way gives an irrational sum at base two.

Indeed, take three distinct primes of one color in Theorem~\ref{th:colour}.
Each marked pair ignores at least one of the three directions, so its
contributions to the eight corners cancel modulo two. This contradicts
\eqref{eq:colour}. The same proof with \(d+1\) directions works for
sums modulo two of terms each depending on at most \(d\) prime valuations,
provided only finitely many terms contribute at any integer.
In either case we may change \(O(X^{1-\eps})\) decisions through \(X\)
for a fixed \(\eps>0\), provided the resulting selection is infinite.
Each corner of a fixed cube is an injective function of the base, so
these changes affect only \(O(X^{1-\eps})\) bases.

\section{Reading a rational sum at different positions}\label{sec:plan}

Assume from now on that \(L_b(f)\) is rational.
Write \(F(y)=\sum_{d\mid y}f(d)\) and choose an integer \(L\ge1\) with
\(L L_b(f)\in\Z\). Expanding each geometric series, multiplying by
\(L b^m\) and removing the integral prefix gives
\begin{equation}\label{eq:integer}
        T(m)=L\sum_{j\ge1} b^{-j}F(m+j)\in\Z\qquad(m\ge0).
\end{equation}
These rearrangements converge absolutely since \(F(y)\le C\tau(y)\),
where \(\tau\) counts positive divisors. We call \(j\) the depth.
Erd\H{o}s used the divisor expansion and congruences at consecutive
arguments for the full series \cite[pp.~63--64]{E48} and the restricted
count for subsums \cite[pp.~222--223]{E68}.

\subsection{Making one position detectable}

Suppose first that \(b=2\) and \(f=\ind_A\). If \(p\) occurs exactly
once in \(y\), its divisors come in pairs \(d,pd\), \(d\mid y/p\).
Whenever membership agrees within each pair, \(F(y)\) is even.
Two independent pairings with agreement in both directions give
divisibility by four. At depth \(j\) we want divisibility by \(2^j\),
because then that entire term in~\eqref{eq:integer} is integral.

There will be exceptions, especially at small divisors. The useful
distinction is between divisors we can list before choosing \(m\) and
those involving a prime we have left free. We will ensure that the latter
primes are large. If there are too few disagreements, the divisors we
cannot list contribute zero modulo \(2^j\) with high probability.
This leaves the first \(K\) residues predictable. But we can still
choose whether to insert a product of primes at depth \(K+1\). We will
make the effect of that choice visible in the fractional part of the
first \(K\) terms. This contradiction proves the multiplicative assertion.

\subsection{Comparing nearby arguments}

Few changes between consecutive integers do not imply agreement
between \(d\) and \(pd\). We need a different pairing.
Following Tao and Ter\"av\"ainen \cite[\S\S5.1--5.2]{TT}, consider
several starting points \(m_i\) such that at an early depth
\[
                 p_i(m_i+j)=p_k(m_k+j)=y
\]
for two distinct primes \(p_i,p_k\), each occurring once in \(y\).
The divisors of the two quotients match by replacing \(p_k\) with \(p_i\)
when present. For example, when \(y=101\cdot103\cdot v\) with
\((v,101\cdot103)=1\), the comparison for \(u\mid v\) is between
\(101u\) and \(103u\). A failure of agreement forces a change somewhere
in this short relative interval. If the two primes are congruent
modulo \(h\), we can walk across the interval in steps of \(h\).

A different group of rows will share each numerator at each depth.
Our earlier work on prime pairs \cite[\S\S4--7]{Pairs} and on at most
three prime factors \cite[Lemma~2 and \S\S4--6]{Three} arranged sharing
to reduce the number of possible early contributions. Here a divisor
can have arbitrarily many prime factors. We use closeness of the two
labels to compare all its possible cofactors, and a bound for the
\emph{full} divisor count to control the tail.
If a prime block is also prescribed at the same depth, the very same
walk compares multiplicative differences. This is why we take the
additive difference last.

The counting argument behind the proof is simple. If we can
make \(N\) independent binary choices at depth \(K+1\) and can
recover most of them by looking only at the preceding \(K\) residues
in each row, the early residues must have exponentially many possible
patterns. Sharing the numerators will give too few.

We first give the sampling and separation arguments common to both
proofs. Sections~\ref{sec:pure} and~\ref{sec:parity} use one reading
of~\eqref{eq:integer}. Sections~\ref{sec:add} and~\ref{sec:walk} use
many readings of the same sum. The only prime-pattern input is proved
in Section~\ref{sec:prime}.

\section{Sampling on a progression}\label{sec:sieve}

Congruences will prescribe part of each argument of \(F\).
We want the remaining prime factors to be large at the first few
depths. Farther along we can allow smaller primes since the factor
\(b^{-j}\) is already small. The following version of the simultaneous
sieve of \cite[\S6, Lemma~3]{Pairs} and \cite[\S6]{Three} uses cutoffs
whose logarithms decrease polynomially with depth. This keeps the
expected number of divisors polynomial in \(j\), even with a varying
progression. All logarithms without a subscript are natural.

\begin{lemma}\label{lem:sieve}
Fix \(N\ge1\). In \(Y<n\le2Y\), take any progression
\(n=a+Wu\), \(1\le W\le Y^{1/16}\). Prescribe at most \(N\) integer
shifts \(s_i(j)\) at each depth \(1\le j\le\sqrt Y\), with
\(1\le y=n+s_i(j)\le3Y\) throughout the progression. Put
\[
   \rho_j=\frac{1}{2^{20}N(j+1)^3},\qquad z_j=Y^{\rho_j},\qquad
   J=\lceil100\log\log Y\rceil.
\]
For \(Y\) sufficiently large in terms of \(N\), there is a subset of
relative size at least \(\exp(-O_N((\log\log Y)^2))\) on which, at
every \(j\le J\), each prime factor of \(y\) outside \(W\) is at most
\(2Nj\) or exceeds \(z_j\).
Under uniform sampling from this subset,
\begin{align}
 \Prob(u\equiv c\bmod d)&\ll 2^{\omega(d)}/d+Y^{-2/3},\label{eq:class}\\
 \E\,\omega_W(y)&\ll \log(2Nj),\label{eq:omega}\\
 \E\,\tau(y/g)&\ll (2Nj)^A\exp\left(A\sum_{p\mid g}1/p\right),
           \qquad g=(a+s_i(j),W),\label{eq:tau}
\end{align}
where the last two bounds are for \(j\le J\). For \(j>J\) we have
\(\E\tau(y/g)\ll(1+\log Y)^2\ll e^{j/20}\).
Here \(\omega\) counts distinct prime factors, \(\omega_W\) omits
primes dividing \(W\), and \(A\) and the implied constants in
\eqref{eq:class}--\eqref{eq:tau} are absolute.
\end{lemma}

\begin{proof}
Use the bands \(z_{k+1}<p\le z_k\) for \(1\le k<J\), putting
all \(p\le z_J\) in band \(J\). For \(p\nmid W\) in band \(k\),
exclude the residues
of \(u\) giving \(p\mid n+s_i(j)\) at depths
\(j\le\min(k,\lfloor p/(2N)\rfloor)\).
Thus we exclude \(\nu_p\le\min(Nk,p/2)\) classes. For \(j\le J\)
a prime \(2Nj<p\le z_j\) would have been excluded.

First give the primes independent uniform residues.
The mean number of hits in band \(k<J\) satisfies
\(\mu_k=\sum\nu_p/p\le8Nk\). Indeed,
\(\sum_{p\le z}(\log p)/p\le2\log z\) by counting multiples in
\(\lfloor z\rfloor!\), and \(\log z_k/\log z_{k+1}\le27/8\).
For the last band, \(\mu_J\le NJ^2\), since
\(\sum_{p\le Y}1/p\le e\log\zeta(1+1/\log Y)\le e\log(1+\log Y)\le J\).
The probability \(V_k\) of no hits is at least \(e^{-2\mu_k}\).
Consequently \(V=\prod V_k\ge\exp(-O(N(J+1)^2))\).

The independent model uses a separate random residue for each prime.
In the actual progression they all come from a single \(u\).
We only need independence on products small enough to count with
a negligible rounding error. The following truncations give a
\emph{relative} estimate even for this small probability.
Truncate inclusion--exclusion in each band at the even order
\(l_k=1000N(k+1)\) for \(k<J\), \(l_J=1000N(J+1)^2\) in
the last band, and at the preceding odd orders \(l_k-1\).
The upper polynomial \(U_k\)
is nonnegative, and the gap \(G_k\) between the bounds has mean
at most
\[
      \mu_k^{l_k}/l_k!\le(e\mu_k/l_k)^{l_k}\le2^{-k-6}V_k.
\]
Pointwise the joint indicator lies between \(\prod U_k\) and
\(\prod U_k-\sum_k G_k\prod_{l\ne k}U_l\), by telescoping the
difference from the upper product. Independence gives model means
between \(0.9V\) and \(2V\). The same estimates hold after omitting
any primes and adjusting \(V\).

Each term, expanded into specified residues, has the independent
probability up to \(O(W/Y)\) by the Chinese remainder theorem.
Counting with multiplicities, there are at most
\[
  (J+1)\prod_{k\le J}(1+Nkz_k)^{l_k}\le Y^{1/16+o(1)}
\]
terms. Indeed \(\sum l_k\rho_k<1/16\), and the other logarithms cost
\(O(N(J+1)^2\log(2NJ))=o(\log Y)\) for fixed \(N\).
Thus at least \(V/2\) of the progression survives.
To bound the numerator of~\eqref{eq:class}, omit the primes dividing
\(d\) and impose the class modulo \(d\) as well. The main term
is at most \(2V\,2^{\omega(d)}/d\), since each omitted factor costs
at most two. The rounding error is unchanged, which proves~\eqref{eq:class}.

For \(j\le J\) the allowed primes outside \(W\) through \(3Y\) have reciprocal sum
\(O(\log(2Nj))\). Use the harmonic sum through \(2Nj\), then sum
over intervals \((z^{1/2},z]\) starting at \(3Y\) until reaching
\(z_j\) or 2. Each costs at most four by the factorial estimate,
and the number required is \(O(1+\log(1/\rho_j))\).
Sum~\eqref{eq:class} over the permitted primes up to \(\sqrt{3Y}\)
and allow one larger factor to obtain~\eqref{eq:omega}.

Finally, \(y/g\) is affine in \(u\) with coprime coefficients.
Divisibility by \(d\) is impossible or specifies one class.
Count its divisors through \(\sqrt{3Y}\) and double. The rounding
terms sum to \(O(Y^{-1/6})\). A prime from \(W\) that divides \(y/g\)
also divides \(g\), so the main sum is bounded by a constant times
\[
           \prod_{p\ {\rm allowed}}\left(1+\frac{2}{p-1}\right),
\]
including the primes of \(g\). This proves~\eqref{eq:tau}.
Beyond \(J\) just use \(2^{\omega(d)}\le\tau(d)\) and
\(\sum_{d\le 3Y}\tau(d)/d\le(1+\log(3Y))^2\).
\end{proof}

At a fixed depth where the valuations at all primes in \(W\) are exact
and \(W\) includes all primes through \(2Nj\), the remaining factor has
all prime divisors greater than \(z_j\). It is squarefree with probability
\(1-o(1)\). Indeed, sum~\eqref{eq:class} at \(d=p^2\) over
\(z_j<p\le\sqrt{3Y}\), at cost \(O(1/z_j+Y^{-1/6})\).
We can also avoid any bounded list of primes outside \(W\) with that
probability. The primes on the list may vary with \(Y\).

\section{Choosing the contribution at a single depth}\label{sec:signal}

Suppose we know the first \(K\) terms in~\eqref{eq:integer} modulo one.
By integrality we then know the distance of the remaining sum to the
nearest integer. Can we tell from this distance whether we inserted a
chosen product of primes at depth \(K+1\)?

To see the sizes involved, write the remaining sum as
\[
  Lb^{-(K+1)}\left(F(m+K+1)+\sum_{s\ge1}b^{-s}F(m+K+1+s)\right).
\]
Inside the parentheses the sum over \(s\) will usually be at most
\(b^{o(K)}\). Without the chosen primes the first term will usually be
that small too. With them we want
\[
             b^{(K-1)/2}\le F(m+K+1)\le b^{3K/4}.
\]
The lower bound makes the change stand out above the later terms.
A threshold of \(b^{K/4}\) inside the parentheses would easily separate
the two sizes. But we see only the distance to the nearest integer.
A contribution of exactly one to \(T(m)\) would be invisible.
The upper bound keeps the contribution at most
\(Lb^{-1-K/4}<1/4\) for large \(K\), leaving room for the later terms.
We can therefore read the choice from this distance using a threshold
of order \(b^{-3K/4}\).

The difficulty is that prescribing a prime can introduce many selected
divisors at once. We first find products giving the lower bound.
Additional prime factors can only increase \(F\), so we require the
upper bound to hold even with room for \(\lceil\sqrt K\rceil\) extra
primes that may occur by chance.

\subsection{A supply of selected divisors}

We use the following observation from the averaging argument for thin
sets \cite[pp.~222--223]{E68}, \cite[Appendix A]{Cook}.
Summing over the next multiples of each divisor gives
\begin{equation}\label{eq:positivity}
  \frac{T(m)-T(0)}L
    =\sum_{d\ge1} f(d)\frac{b^{m\bmod d}-1}{b^d-1}\ge\frac1L
                 \qquad(m\ge1).
\end{equation}
The difference of the integers is strictly positive because some
\(d>m\) is selected.

Two versions of the supply will be useful.
In the \emph{fixed} version we use arbitrary finite sets of primes,
avoiding any prescribed finite list. In the \emph{varying} version we
are given a sequence \(X=X_\ell\) with \(\ell\to\infty\) and
\(\log X\ge\ell^{40}\). The primes must exceed \(X^{1/\ell}\), and we
may pass to a subsequence. Write \(v(V)=\prod_{p\in V}p\).

\begin{lemma}\label{lem:supply}
In either version there is a fixed \(a\ge1\) and there are arbitrarily
large fixed integers \(K\) with an associated integer \(t\) and a list
of boundedly many excluded primes such that the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item There are arbitrarily many disjoint nonempty sets \(V\), each of
size at most \(t\), avoiding the list, with
\(F(av(V))\ge b^{(K-1)/2}\).
\item For every \(V\) avoiding the list with
\(|V|\le t+\lceil\sqrt K\rceil\), one has \(F(av(V))\le b^{3K/4}\).
\end{enumerate}
In the varying version (a) holds with \(v(V)\le X^\gamma\) for any
fixed \(\gamma>0\), and (b) is required only for \(v(V)\le X^{1/u_0}\)
for some fixed integer \(u_0\ge2\). In (a) the maximum size of a
disjoint family tends to infinity along the subsequence. The list in
(b) may vary with \(\ell\). All primes used are coprime to \(a\).
\end{lemma}

\begin{proof}
The extra contribution in~\eqref{eq:positivity} cannot always
come from the tail. We use this to find a selected divisor
of the form \(a v(V)\) with
\(a\) and \(|V|\) bounded. Apply Lemma~\ref{lem:sieve} with one
shift \(j\) per depth and \(m\) a multiple of \((2M+2)!\)
in \((Y,2Y]\), for a large fixed \(M\).
The gcd in~\eqref{eq:tau} divides \(j\). Thus
\(\E F(m+j)\ll_C(1+j)^{O(1)}\) through \(J\). Between \(J\)
and \(\sqrt Y\) the same bound with an extra \(e^{j/20}\) holds
by \(\tau(m+j)\le\tau(g)\tau((m+j)/g)\). Afterwards use \(C(2Y+j)\).
Choose \(M\) so the expected tail after \(M\) in \(T(m)/L\)
is below \(1/(4L)\) for large \(Y\). This choice is possible
because the polynomial bound is independent of \(M\).

For \(j\le M\) the part of \(m+j\) supported on the factorial
is exactly \(j\). All other primes exceed \(Y^{\rho_M}\) and,
with probability tending to one, occur to the first power and avoid
any bounded list. Take a sample with these properties and tail
below \(1/L\). By~\eqref{eq:positivity} some \(F(m+j)>F(j)\)
for \(j\le M\). Thus \(f(a v(V))>0\) for a divisor \(a\mid j\) and a
nonempty set \(V\) of at most \(2/\rho_M\) remaining primes.

In the fixed version let \(Y\) tend to infinity. In the varying
version use \(Y=X^{1/(2u)}\) for any fixed integer \(u\ge2\).
Eventually \(Y^{\rho_M}>X^{1/\ell}\) and \(3Y<X^{1/u}\).
Avoiding an arbitrary bounded list gives arbitrarily many disjoint
sets, by successively excluding the primes already used. One value
of \(a\le M\) suffices, simultaneously for every fixed \(u\) after
extraction. Indeed pass diagonally so that each maximum disjoint
family size for each \(a,u\) stays bounded or tends to infinity.
The nonempty sets of successful \(a\)'s decrease as \(u\) increases.

Fix this \(a\). To allow for the extra primes, we look for a size \(t\)
at which increasing the number of available factors by about \(\sqrt K\)
causes only a small relative increase in the logarithm of the count.
Let \(D(t)\) be the largest integer threshold for
\(F(av(V))\) attained or exceeded by arbitrarily many disjoint
nonempty sets of size at most \(t\), taking zero if none exist.
In the varying version require this at every fixed cutoff \(X^{1/u}\),
\(u\ge2\), along the same subsequence. Make the preceding diagonal
extraction also for \(t,u\) and all integer thresholds. Clearly
\(D(t)\le C\tau(a)2^t\). Also \(D(t)\gg t\) for large \(t\).
Take unions of \(\lfloor t/\lceil2/\rho_M\rceil\rfloor\) disjoint
witnesses just found. For a union of \(s\) witnesses at cutoff
\(X^{1/u}\), take each product at most \(X^{1/(us)}\) in the varying
version. Their selected divisors are distinct.

For \(d(t)=\log_b\max(1,D(t))\), choose arbitrarily large \(t\) at
which \(d(t)/t^2\) is maximal on the tail starting there. Such maxima
exist since this positive ratio tends to zero. Set \(K=\lceil2d(t)\rceil\).
Then \(K\to\infty\), \(\sqrt K=o(t)\), and
\[
  d(t+\lceil\sqrt K\rceil)
      \le (1+\lceil\sqrt K\rceil/t)^2d(t)\le 3K/4 .
\]
At this larger size the family exceeding \(b^{3K/4}\) has bounded
disjoint matching size, in the varying case at some cutoff \(X^{1/u_0}\).
The union of a maximal disjoint family meets every such set.
Exclude its primes and the primes of \(a\). This costs only boundedly
many witnesses at size \(t\). The empty set satisfies (b) for large \(K\).
\end{proof}

\subsection{The readings and their common numerator}\label{sec:readings}

Fix \(K,t,a\) as in Lemma~\ref{lem:supply}. We put the choice at
\(\kappa=K+1\). There will be \(N\) readings, or rows, with
\(\log N=O(\log^3 K)\). Set
\[
       H=(N+t+K+a+10)^{10},\qquad \rho=\rho_H .
\]
The value of \(H\) gives ample room for the contribution of the
prescribed primes to the far tail. We use either of two settings.
\begin{itemize}[leftmargin=*]
\item For multiplication alone use the fixed version, \(Y=X/4\),
\(N=1\), and \(p_1=\alpha=1,\ c_1=0\). This row requires no prime label.
\item For additive shifts use the varying version,
\(Y=X^{1/(2u_0)}\), with \(N\) distinct prime labels \(p_i\) and
integers \(c_i\) of absolute size \(Y^{o(1)}\). The labels tend to
infinity. We give their construction in Section~\ref{sec:add}.
\end{itemize}
Here and below we fix \(K\) first, then take \(X\) sufficiently large
for the estimates at that \(K\). Thus even \(H\) is eventually smaller
than the sieve depth \(J=\lceil100\log\log Y\rceil\). When using the varying version we take
\(X\) along the extracted sequence.

The two prime indices have different roles. A label \(p_i\) identifies
a row, whereas a prime \(p\in E_j\) controls a multiplicative difference
at depth \(j\) in every row. With one row we omit the label congruence
in (c) below. At depths \(1\le j\le K\) we can specify finite disjoint
sets \(E_j\) of primes above \(2NH\), with positive exponents \(e_p\) and
\[
        B_j=\prod_{p\in E_j}p^{e_p+1},\qquad
        M_j=\prod_{p\in E_j}p^{e_p},\qquad
        \prod_{j\le K}B_j\le Y^{\rho/16}.
\]
Empty sets are allowed. In the fixed version take all these primes
above those in a chosen witness \(V_1\) from Lemma~\ref{lem:supply}(a).
In the varying version they are below all labels, which in turn are below
\(X^{1/\ell}\). Choose disjoint witnesses \(V_i\) in that version
so small that \(\prod_i v(V_i)^2\le Y^{\rho/16}\), possible by taking
\(\gamma\) sufficiently small in the lemma. All witness primes exceed
\(2NH\), by avoiding a further fixed list if needed.

We prescribe \(n\) in \((Y,2Y]\) and read at
\[
   m_i=\frac{n-c_i}{p_i},\qquad
   s_i(j)=jp_i-c_i,\qquad y_i(j)=n+s_i(j)=p_i(m_i+j).
\]
Let \(I_i(j)=\{k:s_k(j)=s_i(j)\}\). We list the requirements on the
labels so that the arithmetic part of the proof can be checked now.
For each prime \(p\le2NH\) put \(a_p=v_p(a)\) and choose
\[
 d_p=\begin{cases}p+1&p\mid a,\\3&p=2,\ p\nmid a,\\2&\text{otherwise}.\end{cases}
\]
Let \(W_0\) be the product of powers \(p^{J_p}\) greater than \(H\)
and than every \(|p^{a_p}+d_p(j-\kappa)|\) for \(1\le j\le H\).
We require
\begin{align}
 p_i&\equiv\alpha,\quad c_i\equiv0\pmod{W_0\prod_{j\le K}B_j},
               \qquad (\alpha,W_0\prod_{j\le K}B_j)=1,
                      \label{eq:modlabels}\\
 |s_i(j)-s_k(j)|&<\min_l p_l\quad(1\le j\le H),\qquad
       |I_i(j)|=1\quad(\kappa\le j\le H).\label{eq:separate}
\end{align}
In particular shifts at different depths through \(H\) are distinct
by reduction modulo \(W_0\). For one row all these conditions hold.

Choose independent fair bits \(\xi_i\). The congruences have three
jobs. Small primes fix the factor \(a\) at the chosen depth.
The primes in \(E_j\) supply the divisibility used at earlier depths.
The labels arrange that division by \(p_i\) removes exactly one factor.

We want the part of \(m_i+\kappa\)
supported on prescribed primes to be \(a v(V_i)^{\xi_i}\). At all
other depths through \(H\) the prescribed parts should be independent
of the bits. Use the Chinese remainder theorem as follows.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item At \(p\le2NH\) prescribe
\(n\equiv\alpha(-\kappa+p^{a_p}/d_p)\pmod{p^{J_p}}\).
Here division uses a unit. The small-prime part \(h_j\) of \(y_i(j)\)
is fixed through \(H\), independent of the row. It equals \(a\) at
\(\kappa\). For all \(j\ge1\) the gcd with \(W_0\) divides
\begin{equation}\label{eq:smallpart}
 |(2u+1)(3u+1)\prod_{p\mid a}(d_p u+p^{a_p})|,\qquad u=j-\kappa.
\end{equation}
No factor vanishes, and the expression is \(O_a((j+K+1)^{O_a(1)})\).
Grouping the primes with the same linear factor keeps this independent of \(N\).
\item For \(p\in E_j\) prescribe
\(n+j\alpha\equiv p^{e_p}\pmod{p^{e_p+1}}\).
This gives the exact valuation in every row at \(j\), with the prime
absent elsewhere through \(H\).
\item For a prime label \(p_i\), prescribe \(n\equiv c_i\bmod p_i^2\).
Then \(m_i\) is integral, and \(v_{p_i}(y_i(j))=1\) through \(H\).
The strict inequality in~\eqref{eq:separate} makes \(p_i\) absent in
other rows at this depth unless their shifts agree.
\item For \(p\in V_i\), if \(\xi_i=1\), prescribe
\(n+s_i(\kappa)\equiv p\bmod p^2\). Otherwise choose a class modulo
\(p^2\) avoiding all shifts through \(H\) modulo \(p\).
There are at most \(NH\) shifts. In the varying case \(p>X^{1/\ell}\)
and we will have \(\max_{i,j\le H}|s_i(j)|=o(X^{1/\ell})\),
an additional size requirement on the labels. Hence the prescribed
divisibility occurs only at the designated position. For one row,
all differences of the shifts through \(H\) are smaller than \(p\).
\end{enumerate}

Let \(W\) be the product of these moduli. For large \(X\), \(W\le
Y^{\rho/4}\). In the fixed case only the \(B_j\) can grow. In both
cases the modulus is independent of the bits. After choosing the bits
sample \(n\) by Lemma~\ref{lem:sieve} in the resulting progression.
The size hypothesis on shifts through \(\sqrt Y\) follows from the
subpower size of \(p_i,c_i\). In particular \(m_i\ge0\).
For \(1\le j\le H\) we have
\begin{equation}\label{eq:decomp}
 y_i(j)=h_j\left(\prod_{k\in I_i(j)}p_k\right)
 \begin{cases}
   M_j& j\le K,\\
   v(V_i)^{\xi_i}& j=\kappa,\\
   1&\kappa<j\le H
 \end{cases}
 \ \cdot w_i(j),\qquad (w_i(j),W)=1 .
\end{equation}
Every prime of \(w_i(j)\) exceeds \(Y^\rho\).
Rows with a common numerator have the same \(w_i(j)\).

\subsection{Recovering the choices}\label{sec:read}

\begin{lemma}\label{lem:read}
For sufficiently large \(K\) from Lemma~\ref{lem:supply} and then
sufficiently large \(X\), the array
\begin{equation}\label{eq:residues}
        \big(F(m_i+j)\bmod b^j\big)_{i\le N,\ j\le K}
\end{equation}
cannot lie with probability at least \(3/4\) in any list of size at most
\(\exp(N/16)\) fixed before choosing the bits and sampling \(n\).
\end{lemma}
\begin{proof}
First fix a single row. With probability \(1-o(1)\) as \(X\) grows,
\(w_i(\kappa)\) is squarefree and avoids the exclusion list.
In the varying case its primes exceed \(X^{1/\ell}\) for large \(\ell\).
By~\eqref{eq:omega}, the probability of more than \(\lceil\sqrt K\rceil\)
distinct factors is \(O(\log(2N\kappa)/\sqrt K)=o_K(1)\).
On the remaining event Lemma~\ref{lem:supply} applies, since the entire
argument is at most \(3Y\), and \(3Y\le X^{1/u_0}\) in the varying
case. Put \(\eps_K=b^{-3K/4}\). At depth \(\kappa\) the contribution
to~\eqref{eq:integer} satisfies
\begin{align*}
  \xi_i=0:\quad& Lb^{-\kappa} F(m_i+\kappa)
       \le Lb^{-\kappa} C\tau(a)2^{\lceil\sqrt K\rceil}=o_K(\eps_K),\\
  \xi_i=1:\quad& 4\eps_K\le Lb^{-\kappa} b^{(K-1)/2}
       \le Lb^{-\kappa} F(m_i+\kappa)
       \le Lb^{-\kappa} b^{3K/4}<1/4 .
\end{align*}
The lower bound uses \(F(d)\le F(e)\) when \(d\mid e\).

We check that the rest of the tail cannot usually hide this distinction.
For \(\kappa<j\le H\) the prescribed part of \(y_i(j)\) is \(h_j p_i\).
Dividing by the label removes it exactly. Equations~\eqref{eq:tau}
and~\eqref{eq:smallpart} give
\[
      \E F(m_i+j)\ll_{a,C} \big(2N(j+K+1)\big)^{O_a(1)} .
\]
Here \(\sum_{p\mid h_j}1/p\le1+\log h_j\), and one more prime
in~\eqref{eq:tau} costs a constant. After weighting by \(Lb^{-j}\)
the sum in this range is \(b^{-K+o(K)}\).

Take \(Y\) large enough that \(J>H\).
For \(H<j\le\sqrt Y\), the label and witness squares in \(W\)
contribute at most \(3^{N(1+t)}\) to the divisor count of
\(g=(y_i(j),W)\). A bound by the size of \(W\) would fail here.
For each earlier depth \(l\) the entire part of \(g\) from \(B_l\)
divides \((j-l)^2\). In fact \(y_i(j)-y_i(l)=(j-l)p_i\).
If \(p\in E_l\) and \(v_p(j-l)<e_p\) the smaller valuation is exact.
Otherwise the gcd uses at most \(e_p+1\le2v_p(j-l)\) copies.
Thus \(\prod_{l\le K}(j-l)^2\le j^{2K}\) bounds all these parts,
irrespective of the number of prescribed primes. Using
\(\tau(y_i(j))\le\tau(g)\tau(y_i(j)/g)\) in Lemma~\ref{lem:sieve},
including its weaker bound past \(J\), we obtain
\[
 \E F(m_i+j)\ll_{a,C}
    \exp\!\big(j/20+O_a(N(1+t)+(K+1)\log(2Nj))\big).
\]
The term inside the \(O_a\) is \(o(j)\) uniformly for \(j>H\)
as \(K\to\infty\), by the choice of \(H\). This leaves geometric
decay even at \(b=2\).
Finally, use \(C(3Y+j)\) beyond \(\sqrt Y\).
The expected tail after \(\kappa\) is therefore \(o_K(\eps_K)\)
for sufficiently large \(X\) at each \(K\).

From the early residues predict a one if
\[
       \dist\left(L\sum_{j\le K} b^{-j} F(m_i+j),\Z\right)>2\eps_K,
\]
and zero otherwise. By~\eqref{eq:integer} this is the distance of the
tail starting at \(\kappa\) to the nearest integer. When the bounds
at \(\kappa\) hold and the later terms sum to less than \(\eps_K\),
the tail is below \(2\eps_K\) for a zero and between \(4\eps_K\)
and \(1/2\) for a one. Markov's inequality therefore gives error
probability \(o_K(1)\) per row, uniformly in the bits.
Hence with probability \(1-o_K(1)\) at most \(N/4\) predictions
are wrong. For any fixed prediction the number of agreements with the
fair bits has the binomial law. The probability of at least \(3N/4\)
agreements is at most \(e^{-N/8}\), by the exponential moment bound
\(\cosh(u/2)\le e^{u^2/8}\) at \(u=1\) for each centered bit.
After taking the union over the list this gives \(e^{-N/16}\).
For \(N\ge16\) this is below \(1/2\). For \(N<16\) the probability
of any prediction error is \(o_K(1)\), and the probability of guessing
the entire vector with a fixed list is at most
\(\lfloor e^{N/16}\rfloor/2^N\le1/2\). Either bound contradicts
the proposed probability \(3/4\).
\end{proof}

\section{Changes under multiplication}\label{sec:pure}

\subsection{Divisibility from missing coordinates}

Consider a rectangular array of integers, with each coordinate running
from \(0\) to \(s-1\). Write \(\nabla_U\) for taking one forward
difference in each coordinate in \(U\), on the points where all those
steps stay inside the array.

\begin{lemma}\label{lem:box}
If \(\nabla_U G\) vanishes everywhere for each of \(j\) disjoint
nonempty sets \(U\) of coordinates, then \(s^j\) divides the sum of
the array \(G\).
\end{lemma}
\begin{proof}
Let \(Z_p\) set coordinate \(p\) to zero. Expand
\[
            G=\prod_p\big(Z_p+(1-Z_p)\big)G .
\]
In each term let \(S\) consist of the coordinates where \(1-Z_p\)
was chosen. The term is independent of all other coordinates.
If \(S\) contains any one of the given blocks \(U\), the term vanishes.
Indeed \(\prod_{p\in U}(1-Z_p)G\) is a sum of the unit differences
\(\nabla_U G\), by telescoping from zero in each direction.
Every surviving term therefore omits at least one coordinate from
each block. Summing in those \(j\) coordinates gives the factor \(s^j\).
\end{proof}

For instance, on four binary coordinates suppose the difference in
directions 1 and 2 vanishes, and so does the difference in directions
3 and 4. A surviving term can use coordinates 1 and 3, but then the
sum repeats it four times. No individual direction has to give a
constant function.

\subsection{Proof of Theorem~\ref{th:blocks}\textup{(i)}}

Use the fixed setting of Section~\ref{sec:readings}, with \(K\)
large enough for Lemma~\ref{lem:read}. Fix the witness \(V_1\), and
take \(P_0\) above \(2H\) and all its primes. Put
\[
 R=1+2+\cdots+K,\qquad 0<\delta<\rho/(100bR).
\]
Suppose \(R\) disjoint blocks fail at some sufficiently large \(X\).
Give \(j\) of them to each depth \(j\le K\), let \(E_j\) be their
union and put \(e_p=br_p-1\). This uses
\(\prod B_j\le X^{bR\delta}\le Y^{\rho/16}\).

Write \(y=n+j=h_j M_j w\) as in~\eqref{eq:decomp}. The divisors of
\(h_j M_j\) give a fixed contribution to \(F(y)\). For every
\(d\mid h_j\) and \(v\mid w,\ v>1\), we have to sum
\[
               f\left(dv\prod_{p\in E_j}p^{z_p}\right),
                 \qquad 0\le z_p<br_p .
\]
Split according to the residues of \(z_p\) modulo \(r_p\). In each
resulting box the side length is \(b\), and a unit step in coordinate
\(p\) multiplies the argument by \(q_p\). If the sum is nonzero
modulo \(b^j\), Lemma~\ref{lem:box} gives one of the assigned blocks
\(U\) and an argument \(n_0\) with
\[
    D_U f(n_0)\ne0,\qquad n_0 Q_U\mid y,\qquad
    v_p(n_0)<(b-1)r_p\quad(p\in U).
\]
The valuation bound expresses exactly the room for a further step.
Since \(v>1\), \(n_0>Y^\rho>X^\delta\), and \(y\le X\).

For each block there are fewer than \(X^\delta\) possible \(n_0\).
Before sieving, the probability of \(n_0\mid n+j\) is \(O(W/n_0)\),
by counting all multiples through \(3Y\) and dividing by the progression
size. The sieve costs at most \(Y^{o(1)}\) by Lemma~\ref{lem:sieve}.
Consequently, uniformly in the bit, the probability of any such
occurrence is
\begin{equation}\label{eq:rare}
          \ll R X^\delta W Y^{-\rho+o(1)}=o(1).
\end{equation}
Otherwise all the early residues are the fixed ones from the divisors
of \(h_j M_j\). This contradicts Lemma~\ref{lem:read} with a list of
size one. The proof gives \(B=R-1\) for this part. \(\square\)

\subsection{Where the changes occur for fixed blocks}\label{sec:fixed}

For fixed blocks we can distinguish changes caused by a proper
divisor of the free part \(w\) from those using \(w\) itself. A proper
divisor still leaves room for a sieve. The whole of \(w\), on the
other hand, forces the base to be comparable to \(X\).

\begin{proposition}\label{prop:fixed}
Fix \(R\) disjoint blocks above \(P_0\) as in the preceding proof,
including their powers. Let \(\mathcal B_U(X)\) be the set of bases
counted in Theorem~\ref{th:blocks}\textup{(i)} for \(U\).
There are constants \(c,C_1>0\), allowed to depend on these data,
such that for every sufficiently large \(X\) some block satisfies
\[
     \sum_{n_0\in\mathcal B_U(X)}\frac1{n_0}\ge c
   \quad\text{or}\quad
     \#\big(\mathcal B_U(X)\cap[cX,X]\big)
                   \ge X\exp(-C_1(\log\log X)^2).
\]
\end{proposition}
\begin{proof}
Now \(W\) is fixed. By Lemma~\ref{lem:read}, with probability greater
than \(1/4\) some early residue differs from its prescribed contribution.
As above, this gives \(n_0=d'v\) for an assigned block, with
\(d'\mid h_j M_j\) and \(1<v\mid w\).

If \(v<w\) then \(v\le 3Y^{1-\rho}\), and every prime of \(v\)
exceeds \(Y^\rho\). For any such \(v\) coprime to \(W\), we claim
that the probability of \(v\mid n+j\) after sieving is \(O(1/v)\).
In Lemma~\ref{lem:sieve} omit the first \(k_0\) bands, with \(k_0>H\)
fixed so large that
\(\sum_{k>k_0}l_k\rho_k<\rho/4\) for all sufficiently large \(Y\).
This is possible by convergence of the series for the ordinary
bands and \(l_J\rho_J=O(1/J)\). The omitted bands cost only a
constant in the model density. Every remaining prime is coprime to
\(v\). In the upper truncation impose also the single class modulo
\(v\). The main term before conditioning is \(O(V/v)\), and the
total error is \(O(WY^{-1+\rho/4+o(1)})=o(V/v)\).
Dividing by at least \(V/2\) proves the claim. The finitely many
possibilities for \(d'\) thus give cost \(O(1/n_0)\) per base.

If \(v=w\), then \(n_0=d'(n+j)/(h_j M_j)\gg X\).
Each such base determines \(n\) up to boundedly many choices.
For either bit the sample has size at least
\(X\exp(-O((\log\log X)^2))\). The two bounds on probabilities
and the fixed number of blocks give the alternatives.
\end{proof}

In particular, for all but finitely many primes \(p\), for every
fixed \(r\) the count in Theorem~\ref{th:main}(ii) reaches
\(X^{1-o(1)}\) along some sequence of scales. Otherwise fix \(R\)
such primes above \(P_0\) and one offending power at each. The
corresponding counts would all be \(O(X^{1-\epsilon})\) for a
common \(\epsilon>0\). For bases in \((D,2D]\), apply this count at
cutoff \(2D Q_U\). Since \(Q_U\) is fixed and \(\delta<1\), the lower
cutoff \((2D Q_U)^\delta\) is less than \(D\) for all large \(D\).
Thus the reciprocal sum in this interval is \(O(D^{-\epsilon})\).
Summing over \(D=2^k X^\delta\), \(k\ge0\), gives
\(O(X^{-\delta\epsilon})\), contradicting the first alternative.
The power saving excludes the second as well.

\section{Odd numbers of selected corners}\label{sec:parity}

Now \(b=2\) and \(f=\ind_A\). The difference of two opposite sums on
a rectangle can be two. To detect odd parity we must keep more of the
information in the divisor count. In particular we use the supports
of several monomials together.

\subsection{From a weight to a covering}

A Boolean function \(G\) on a binary cube with coordinate set \(E\)
has a unique representation over \(\Ftwo\) by a sum of squarefree
monomials \(x_S=\prod_{p\in S}x_p\). Indeed the value at \(\ind_T\)
is the sum of the coefficients for \(S\subseteq T\), a triangular
system. Summing the values at \(\ind_T\) for \(T\subseteq S\) recovers
the coefficient at \(S\) modulo two. Thus each monomial present records
odd parity on the face obtained by setting the other coordinates to zero.

\begin{lemma}\label{lem:cover}
If the integer weight \(\sum_x G(x)\) is not divisible by \(2^j\),
one can choose at most \(j\) monomials present in \(G\) so that the
union of their supports misses at most \(j-1\) coordinates of \(E\).
\end{lemma}
\begin{proof}
The usual weight divisibility bound uses the maximum degree
\cite[pp.~179--180]{Carlet}. We keep the actual sets of variables
in the elementary product for parity. If \(\mathcal M\) is the
family of supports, then pointwise
\[
           G(x)=\frac{1-\prod_{S\in\mathcal M}(1-2x_S)}{2}.
\]
Choosing \(h\ge1\) factors with union \(T\) contributes
\((-2)^{h-1}2^{|E|-|T|}\) to the weight. At least one term must
have \(h-1+|E|-|T|<j\).
\end{proof}

This also gives a version with a growing number of directions, at
every sufficiently large cutoff.

\begin{corollary}\label{cor:growing}
Suppose \(L_2(\ind_A)\in\Q\). There are constants \(c,\eta>0\)
such that for every sufficiently large \(X\) some set \(U\) of
\(\lfloor c\log X/\log\log X\rfloor\) primes gives odd parity with
all \(r_p=1\) at at least \(X^\eta\) bases \(n>X^\eta\) coprime to
\(Q_U\), with \(nQ_U\le X\).
\end{corollary}
\begin{proof}
Keep the fixed parameters of Section~\ref{sec:pure} in base two.
Put \(k=\lfloor c\log X/\log\log X\rfloor\), and allocate \(Kk\)
distinct primes to each \(E_j\), disjoint across depths, all above
\(P_0\) and below \((\log X)^2\). The prime number theorem
\cite{PNT} supplies these. Put \(e_p=1\). Then
\(\prod B_j\le X^{4K^2 c}\le Y^{\rho/16}\) for small enough \(c\).

For \(d\mid h_j\), \(v\mid w,\ v>1\), the divisor array is now
binary. A weight nonzero modulo \(2^j\) gives by Lemma~\ref{lem:cover}
a monomial of size at least \(k\), since \(K(k-1)+K-1<Kk\).
Partition its odd face into parallel \(k\)-dimensional faces. Some
one of them is odd. Its base \(n_0\) contains \(v\), is coprime
to its \(k\) directions and divides \(n+j\).
There are at most \(K2^{Kk}=X^{o(1)}\) choices of directions.
If each had fewer than \(X^\eta\) such bases, the estimate
\eqref{eq:rare} with \(\eta=\rho/4\) and this many choices would
again make all early residues predictable.
\end{proof}

\subsection{A common family of tests}

We prove Theorem~\ref{th:colour}. The preceding corollary lets the
directions vary with \(X\). To keep them fixed we track the sum of
reciprocals of successful bases. For fixed blocks, before sieving,
the probability that a given base \(n_0\) divides \(n+j\) at a specified
depth is at most a constant times \(1/n_0\). Conditioning on the sieve
costs only \(X^{o(1)}\), so a power saving in the reciprocal sum would
make the probability of seeing any successful base tend to zero.

There is a second reason to use these weights. Multiplying every
base by a fixed integer divides the total weight by that integer.
Thus, if the weight has no power saving, it still has none after
this change of base. We will use a single interval of successful bases
for a large cube to get a common cutoff for many smaller tests.

Take the same fixed parameters and put \(\theta=\rho/2\).
For a nonempty finite set \(S\) and powers \(\mathbf r=(r_p)_{p\in S}\)
put
\begin{equation}\label{eq:mass}
 \mass_X(S,\mathbf r)=
 \sum_{\substack{n>X^\theta,\ nQ_S\le X\\
           \sum_{T\subseteq S} f(nQ_T)\ \text{odd}}}\frac1n .
\end{equation}
Include also a restricted version of~\eqref{eq:mass} for the prescribed
assignment in the theorem by imposing \(v_p(n)<r_p\) for \(p\in S\).

From the given unbounded sequence extract a subsequence tending to
infinity along which
\[
           -\frac{\log(X^{-1}+\mass_X(S,\mathbf r))}{\log X}
\]
has a limit for every test of either kind. There are countably many
tests, and the harmonic sum bound puts every limit in \([0,1]\).
Call \(S\) good if the limit is zero for every choice of powers.
For the restricted version define goodness separately, using just
the prescribed assignment. Declare the empty set good in both versions.

Two elementary operations explain the use of these definitions.
\begin{enumerate}[leftmargin=*,label=\textup{(\alph*)}]
\item An odd cube splits into two parallel faces when one coordinate
is dropped. At least one face is odd, at base \(n\) or \(nq_p\).
Both maps of bases are injective, and any valuation restrictions on
the remaining primes persist. This proves heredity of goodness,
since the mass at the original bases is bounded by \(1+q_p\)
times the mass for the smaller test.
\item A side \(p^{ur}\) splits into \(u\) successive steps \(p^r\).
Interior faces occur twice and cancel modulo two. If the long test
is odd, a shorter one is odd at \(np^{lr}\) for some \(0\le l<u\).
Thus a positive limit for one test implies a positive limit when its
exponents are replaced by multiples. For one replacement the mass
for the long side is at most \((\sum_{l<u,\,l\ge0}p^{lr})\) times
that for the short one. We use this only without restrictions.
\end{enumerate}
Both operations keep the top corner within the original cutoff and
increase the base weakly.

Call a finite set of primes above \(P_0\) coverable if at most \(K\)
good subsets cover it apart from at most \(K-1\) primes. We claim
there cannot be \(K\) pairwise disjoint noncoverable sets, in either
version. Otherwise assign one such set \(E_j\) to each depth.
For every bad subset of \(E_j\) choose exponents witnessing a
positive limit. By (b) we can use a common assignment on \(E_j\)
by taking least common multiples at each prime. In the restricted
case we simply use the prescribed assignment. All these sets and
powers are fixed. Thus for some fixed \(\lambda>0\) every bad
subset has mass \(O(X^{-\lambda})\) along the subsequence.

Use \(e_p=2r_p-1\) and split the divisor sums as in
Section~\ref{sec:pure}, again with \(v>1\). Each box is now a cube
based at \(n_0=dv\prod_{p\in E_j}p^{z_p}\), \(0\le z_p<r_p\).
If its weight is nonzero modulo \(2^j\), Lemma~\ref{lem:cover}
provides a covering except for at most \(j-1\) primes. At least one
support \(S\) in that covering is bad. Its face at zero has odd
parity. Thus \(n_0>Y^\rho>X^\theta\) contributes to~\eqref{eq:mass}
for \(S\), even with the prescribed restrictions if in force.

Here \(W\) is fixed, so summing the divisibility probability
\(O(W/n_0)\) over the finitely many bad tests and their bases
costs \(O_W(X^{-\lambda})\) before the sieve. After sieving it
still tends to zero. This contradicts Lemma~\ref{lem:read} just
as in~\eqref{eq:rare}, proving the claim.

\subsection{Choosing the colors and scales}

Take a maximal disjoint collection of noncoverable sets. Delete its
finite union and the primes through \(P_0\). Every finite subset of
the remaining primes is coverable. Color each initial segment using
\(K\) colors for good sets and one discard color used at most \(K-1\)
times. Overlaps in a cover cause no problem by heredity. Stabilize
the color of each prime in turn by diagonal extraction. In the limit
every finite monochromatic subset in an ordinary color is good,
and at most \(K-1\) primes are discarded. If both versions are
wanted, intersect the two partitions after both deletions, giving
at most \(K^2\) colors.

For every fixed test in a color the mass is at least \(X^{-o(1)}\).
Each summand is at most \(X^{-\theta}\), giving the assertion at
the common cutoffs. To obtain the stronger count at intermediate
scales, take at stage \(i\) the first \(i\) primes in each color
(or all if fewer), calling this set \(S\). Use exponent \(i!\)
throughout \(S\), or the prescribed exponents for the restricted
version. Go sufficiently far along the subsequence to take a common
\(X_i\) with all these masses at least \(X_i^{-1/i}\).
Require also \(Q_S\le X_i^{1/i}\), and that the total number of
maps of bases needed in (a) and (b) to reach any subset and powers
at most \(i\) be at most \(X_i^{1/i}\). These are finite requirements
at this stage. Only (a) is needed for the prescribed assignment.

In each color some dyadic interval \((D,2D]\) carries mass
\(\gg X_i^{-1/i}/\log X_i\). Each base contributes at most \(1/D\),
so there are \(\gg D X_i^{-1/i}/\log X_i\) successes. Put
\(Y=Y_{i,c}=\min(X_i,2D Q_S)\). The top corners are at most \(Y\),
and \(Y>X_i^\theta\). Since \(D\ge Y/(2Q_S)\), replacing \(D\)
by \(Y\) costs at most a factor \(2X_i^{1/i}\). Passing to a smaller
test by (a) and (b) costs at most another \(X_i^{1/i}\), since each
map is injective. Thus the number of successes for that test is
\[
            \gg \frac{Y X_i^{-3/i}}{\log X_i}=Y^{1-o(1)} .
\]
Every fixed test is reached eventually.
This proves~\eqref{eq:colour} and Theorem~\ref{th:colour}. \(\square\)

\section{Many readings with few early values}\label{sec:add}

We turn to Theorem~\ref{th:blocks}(ii). At each early depth we
will arrange that many rows have the same numerator. If a proposed
translation rarely changes the coefficient, almost all the divisors
of the corresponding quotients will contribute equally across those
rows, up to the precision needed. We should then be able to record
one residue per group of rows. At depth \(\kappa\), however, we
want a separate choice for \emph{every} row. We first construct the
pattern of coincidences, then realize it with primes.

\subsection{The parameters in a putative failure}

If the assertion is false, take the proposed constants to be
\(B=\ell-1,\ P_0=\ell,\ \delta=1/\ell^4\). We obtain a sequence
\(\ell\to\infty,\ X=X_\ell,\ \log X\ge\ell^{40}\) and, for each
\(\ell\), a list of \(\ell\) disjoint failing blocks. Put
\[
                    P=X^{1/\ell^2},\qquad Z=X^{1/\ell^4}.
\]
For each block \(U\) we have \(Q_U\le Z\) and a shift \(1\le l_U\le Z\)
for which
\begin{equation}\label{eq:bad}
 \#\{d>Z:(d+l_U)Q_U\le X,\quad
            D_U f(d+l_U)\ne D_U f(d)\}<Z .
\end{equation}
The point of the two different powers is that \(Z=P^{o(1)}\).
We can afford to pay for every change in~\eqref{eq:bad} if we save
a fixed power of \(P\) on each one.

Apply the varying version of Lemma~\ref{lem:supply}, passing to its
subsequence. Take \(K\) large, \(Y=X^{1/(2u_0)}\), and use
Section~\ref{sec:readings}. All estimates with \(K\) fixed will
hold for sufficiently large \(\ell\) on this subsequence. Assign
one failing block \(U_j\) to each \(j\le K\), and put
\[
       l_j=l_{U_j},\qquad E_j=U_j,\qquad
       e_p=r_p b^j-1\quad(p\in E_j),\qquad B_j=Q_{U_j}^{b^j}.
\]
In Section~\ref{sec:pure} we used \(j\) disjoint blocks of side
length \(b\) to get divisibility by \(b^j\) while keeping the base
valuations small. Here the valuations are unrestricted. We can use
one block of side length \(b^j\) because we compare every entry of
the box across the same two rows. The purely additive case has all
blocks empty.

\subsection{A reflection in each digit}

We seek pairs of integers \((u_i,v_i)\) with all \(u_i\) distinct.
Their projections \(ju_i-v_i\) should take very few distinct values
for \(1\le j\le K\) and become injective at \(j=\kappa\).
For a single digit of size \(R\) take the pairs
\[
         (R-x,\ x^2-\kappa x),\qquad 0\le x\le R .
\]
Their projections are \(jR+(\kappa-j)x-x^2\).
For example, at \(j=\kappa-3,\ R=4\), subtracting \(jR\) gives
\(0,2,2,0,-4\). The pairs \(0,3\) and \(1,2\) merge.
At \(\kappa\) the five values are all different.

Use each size \(R=1,2,4,\ldots,2^{\lceil\log_2 K\rceil}\) in
\(J_0=\lceil64\log(K+1)\rceil\) independent places. Take all
possible strings, numbering them by \(i=1,\ldots,N\). Then
\(\log N=J_0\sum_R\log(R+1)=O(\log^3 K)\), so we can now fix
\(H\) and \(\rho\). Form the pairs \((u_i,v_i)\) by concatenating
the two entries using the same integer radix, greater than every
absolute one-place difference of first entries and of projections
through \(H\). Equality of concatenated projections is then equivalent
to equality in each place, by reducing modulo the radix successively.

For \(j\ge\kappa\) each projected digit decreases strictly in \(x\).
For \(j<\kappa\) set \(d=\kappa-j\) and take the least size \(R\ge d\).
Reflection \(x\mapsto d-x\) on \([0,d]\) loses
\(\lfloor(d+1)/2\rfloor\) out of \(R+1\) possible values, at least
one eighth of them. The copies at this one size alone give
\begin{equation}\label{eq:groups}
        \#\{ju_i-v_i:1\le i\le N\}
           \le N(7/8)^{J_0}\le N(K+1)^{-8}\qquad(1\le j\le K).
\end{equation}
The number of places controls the ratio in~\eqref{eq:groups}.
The radix affects only the sizes of the resulting integers, which
are fixed before \(\ell\) tends to infinity.

\subsection{Prime labels}

We use the following special case of the relative hypergraph method.
We give its proof in Section~\ref{sec:prime} to check uniformity in the
modulus.
\begin{lemma}\label{lem:labels}
Let \(u_1,\ldots,u_k\) be distinct fixed integers, \(k\ge3\).
If \(P\to\infty\) and \(Q\ge1\) is an integer with \(Q=P^{o(1)}\),
then for all sufficiently large \(P\) there are integers \(\alpha,\Delta\)
with \(Q\mid\Delta\), \(0<|\Delta|\le P^{1/3}\), such that all the
\(\alpha+\Delta u_i\) are primes in \([P,2P]\).
\end{lemma}

Use \(k=N\) and
\[
 Q=W_0\prod_{j=1}^K (l_j B_j)=P^{o(1)},\qquad
 p_i=\alpha+\Delta u_i,\qquad c_i=\Delta v_i.
\]
Indeed \(W_0\) is fixed and \(l_j B_j\le Z^{1+b^j}\).
All primes in the blocks are eventually above \(2NH\) and at most
\(Z<P\). The labels are units modulo \(Q\), and satisfy
\eqref{eq:modlabels}. The shifts are
\[
                  s_i(j)=j\alpha+\Delta(ju_i-v_i).
\]
Through \(H\) their differences at one depth are \(O_K(P^{1/3})\)
with all the row data fixed. We get~\eqref{eq:separate}, and the
shifts themselves are \(O_K(P)=o(X^{1/\ell})\). The construction of
Section~\ref{sec:readings} therefore applies, including the size
bound on \(\prod B_j\). We used the shifts \(l_j\) to constrain
\(\Delta\) only. They impose no congruences on the sampled integer
\(n\) and may have common factors with any \(B_j\).

\section{What a change can affect}\label{sec:walk}

\subsection{Comparing the divisors in one group}

Fix \(j\le K\) and a group \(I\) with a common shift \(s\) at depth
\(j\). Formula~\eqref{eq:decomp} reads
\[
        n+s=g w,\qquad
        g=h_j M_j\prod_{i\in I}p_i,\qquad (w,W)=1.
\]
The term \(F(m_i+j)\) is \(F(gw/p_i)\).
Subtract \(F(g/p_i)\), which is known in advance. We will show that
the remaining sums are equal modulo \(b^j\) across \(I\) with high
probability.

Take two rows \(i,k\in I\). Common divisors of the two quotients
cancel, and the rest correspond by exchanging \(p_i,p_k\).
For \(v\mid w,\ v>1\), and
\(d_0\mid h_j\prod_{\nu\in I\setminus\{i,k\}}p_\nu\),
write \(A=d_0p_k,\ B=d_0p_i\), interchanging the rows so \(A<B\).
The comparison is
\begin{equation}\label{eq:comparison}
  \sum_{0\le z_p<r_p b^j\ (p\in U_j)}
  \left[
  f\left(Av\prod_{p\in U_j}p^{z_p}\right)-
  f\left(Bv\prod_{p\in U_j}p^{z_p}\right)
  \right].
\end{equation}
Split into boxes by reducing each \(z_p\) modulo \(r_p\).
If~\eqref{eq:comparison} is nonzero modulo \(b^j\), use
Lemma~\ref{lem:box} with one block and side length \(b^j\).
At some internal position, multiplying \(A,B\) by the same
\(\prod p^{z_p}\) gives \(A',B'\) with
\[
              D_{U_j} f(A'v)\ne D_{U_j} f(B'v).
\]
For an empty block this follows directly with \(A'=A,\ B'=B\).

The endpoints differ by a multiple of \(l_j\), since \(l_j\mid\Delta\).
Also \(A'v\ge v>Y^\rho>Z\) and \(B'vQ_{U_j}\le X\), since the
last corner divides one of the quotients. Walking between the endpoints
in steps of \(l_j\) must encounter a change \(d\) in~\eqref{eq:bad}.
Consequently
\begin{equation}\label{eq:interval}
              d/B'<v\le d/A',\qquad
              B'/A'=1+O_K(P^{-1/2}).
\end{equation}
Here \(|p_i-p_k|\ll_K P^{1/3}\). No estimate for the number of
steps in the walk is needed.

\subsection{Two ways to count the exceptional divisors}

Fix one change \(d\) and one pair \(A',B'\). First count on the
progression before the sieve, for any fixed choice of bits.
We bound the event described by~\eqref{eq:interval} together with
the required lower bound on prime factors of \(w\).

If \(1<v<w\), then
\[
                    Y^\rho<v\le3Y^{1-\rho},
\]
since both \(v\) and \(w/v\) contain a prime exceeding \(Y^\rho\).
For \(v\) coprime to \(W\), the condition \(v\mid n+s\) costs at
most \(1/v+O(W/Y)\). In the short interval~\eqref{eq:interval}
the reciprocal sum is \(O_K(P^{-1/2}+Y^{-\rho})\), by integrating
\(1/x\) and allowing one endpoint. All the rounding errors together
cost \(O(WY^{-\rho})\).

If \(v=w\), there is no omitted prime to give the upper bound on \(v\).
Instead \(v=(n+s)/g\) exactly. Clip~\eqref{eq:interval} at \(3Y/g\)
and multiply the interval by \(g\). Its length is \(O_K(YP^{-1/2})\)
regardless of the size of \(g\). The probability is therefore
\(O_K(P^{-1/2}+W/Y)\).

There are \(Z=P^{o(1)}\) or fewer changes per depth. The number
of rows and depths is fixed, and so is the number of choices of
\(d_0\) up to a bound independent of \(\ell\). The number of additional
multipliers in a box comparison is at most
\(\tau(M_j)\le B_j=P^{o(1)}\), even when a block grows. The cost of
conditioning on the sieve is
\[
            \exp(O_N((\log\log Y)^2))=P^{o(1)},
\]
since \(\ell^2(\log\log X)^2/\log X\to0\). Using \(W\le Y^{\rho/4}\),
the total probability of even one discrepancy tends to zero.

Thus one residue modulo \(b^j\) per group determines all the early
residues except on an event of probability \(o(1)\).
By~\eqref{eq:groups} the logarithm of the number of possible arrays
so described is at most
\[
              \sum_{j=1}^K j(\log b)\,N(K+1)^{-8}
                       =O_b(NK^{-6})<N/16
\]
for sufficiently large \(K\). The fixed contributions \(F(g/p_i)\)
are independent of both the bits and the sample, so this is a list
of the kind excluded by Lemma~\ref{lem:read}. This proves
Theorem~\ref{th:blocks}(ii). Taking the smaller exponent and the
larger bounds in its two parts proves the whole theorem and hence
Theorem~\ref{th:main}. \(\square\)

\subsection{The direction of a change}

At base two there is another way to use the comparison.
For \(f=\ind_A\) and \(r_p=1\) write
\(W_U(n)=\sum_{S\subseteq U} f(nQ_S)\).
Compare the two tables at bases \(n\) and \(n+h\). An entry goes
up if it changes from zero to one and down in the reverse case.

\begin{corollary}\label{cor:transition}
Suppose \(L_2(f)\in\Q\). With suitable constants \(B,P_0,\delta\)
as in Theorem~\ref{th:blocks}(ii), there is a fixed integer \(K_0\ge1\)
such that some block \(U\) from any such list with all \(r_p=1\)
satisfies, for every \(1\le h\le X^\delta\),
\[
 \#\{n>X^\delta:(n+h)Q_U\le X,\quad
             W_U(n+h)\not\equiv W_U(n)\pmod{2^{K_0}}\}\ge X^\delta .
\]
For each such shift and \(1\le k\le |U|/K_0\), there are a fixed
\(k\)-dimensional face and a fixed direction, up or down, such that
at least \(X^{\delta/2}\) of these comparisons have an odd number
of changes in that direction on that face.
\end{corollary}
\begin{proof}
If the first assertion fails, repeat the contradiction sequence
with proposed \(K_0=\ell\) and failure of the displayed count.
Prescribe \(e_p=1\) at depth \(j\) for \(p\in U_j\).
Then~\eqref{eq:comparison} equals \(W_{U_j}(Av)-W_{U_j}(Bv)\).
If it is nonzero modulo \(2^j\), it is nonzero modulo \(2^\ell\)
since \(j\le K\le\ell\). The same walk forces a change modulo
\(2^\ell\) and the same interval estimates give the contradiction.

The difference of the weights is the number going up minus the number
going down. At least one of these two counts is nonzero modulo \(2^{K_0}\).
Apply Lemma~\ref{lem:cover} to that transition indicator. Since
\(|U|\ge K_0 k\), some monomial has size at least \(k\).
As in Corollary~\ref{cor:growing}, there is an odd \(k\)-face.
There are at most \(2\cdot3^{|U|}=X^{o(1)}\) choices of direction
and face, since \(|U|!\le Q_U\le X^\delta\). Pigeonholing proves
the result.
\end{proof}

\section{Finding primes with a common congruence}\label{sec:prime}

We prove Lemma~\ref{lem:labels}. The Green--Tao theorem~\cite{GT} gives long prime progressions.
For a fixed modulus one can get the narrow patterns needed here
from Tao and Ziegler \cite[Theorem~5]{TZ}, with polynomials
\(Q u_i x\) and the primes in \([P,2P]\) as the dense subset. For an arithmetic
progression Shao \cite[Theorem~1.1]{Shao} gives a polylogarithmic
bound on the step. Here the step must be divisible by a prescribed
integer that can itself exceed every power of \(\log P\). We allow
a much longer step and check where the growing modulus enters the
relative removal argument of Conlon, Fox and Zhao~\cite{CFZ}.

\subsection{A family of equal values}

Put
\[
  M=Q\prod_{p\le\log\log P}p\prod_{i<j}|u_i-u_j|,\qquad
  D=M/\varphi(M),\qquad J=\lfloor P^{1/4}\rfloor .
\]
Thus \(M=P^{o(1)}\). For an integer \(t\in[1.1P,1.9P]\) coprime
to \(M\), and \(x_1,\ldots,x_k\) in the integer interval
\(\mathcal I=[-J,J]\cap\Z\), take the forms
\[
       \psi_j=t+M\sum_i(u_j-u_i)x_i
          =\left(t-M\sum_i u_i x_i\right)+u_j M\sum_i x_i .
\]
Each lies in \([P,2P]\) and omits \(x_j\). Regard the \(k\) copies
of \(\mathcal I\) as vertex classes, and the coordinates other than
\(j\) as specifying an edge of type \(j\). We want a tuple with all
forms prime and \(\sum x_i\ne0\). When \(\sum x_i=0\), all forms are
equal. These easy solutions force the existence of a solution off
that diagonal.

The removal lemma we will use says roughly that if there are very
few complete tuples, we can destroy them all by deleting a small
weight of edges. A sparse set of primes needs a normalization for
this statement. We give a prime weight of order \((\log P)/D\)
and bound it by a divisor sum whose products we can average.

Choose a real smooth function \(\chi\) supported in \([-1,1]\) with
\(\chi(0)=1\). Set
\[
 c_\chi=\int_0^\infty|\chi'(v)|^2\,dv,\qquad R=P^\xi,\qquad
             0<\xi<1/(100 k2^k).
\]
On edges of type \(j\) use the weights
\[
  g_j=\frac{\log R}{D c_\chi}\ind_{\psi_j\ {\rm prime}},\qquad
  \nu_j=\frac{\log R}{D c_\chi}
         \left(\sum_{d\mid\psi_j}\mu(d)
                 \chi\left(\frac{\log d}{\log R}\right)\right)^2 .
\]
Here \(0\le g_j\le\nu_j\) because each prime tested exceeds \(R\).
In the next subsection we check the linear forms condition
\cite[Definition~2.8]{CFZ}, uniformly in \(t\).

The diagonal \(\mathcal D=\{x\in\mathcal I^k:\sum x_i=0\}\)
has size \(\gg_k|\mathcal I|^{k-1}\), by taking the first \(k-1\)
coordinates of absolute value at most \(J/k\). We can choose \(t\)
such that
\begin{equation}\label{eq:diagonal}
          |\mathcal I|^{1-k}\sum_{x\in\mathcal D}g_1(x)\ge c_0>0
\end{equation}
with \(c_0\) independent of \(P,Q\). Indeed average over the
\(\asymp P/D\) permissible \(t\), counting complete periods modulo
\(M\). For each fixed diagonal tuple every prime in \([1.2P,1.8P]\)
gives such a \(t\), since the translation is \(P^{1/4+o(1)}\)
and a multiple of \(M\). By the prime number theorem~\cite{PNT}
there are \(\gg P/\log P\) such primes. Multiplication by the
weight gives~\eqref{eq:diagonal} on average.

For this \(t\), one edge of any given type extends to at most one
diagonal tuple, and its weight there is the common weight \(g_1\).
Thus deleting sets of edges of normalized \(g_j\)-weight at most
\(c_0/(2k)\) per type cannot destroy every diagonal tuple of positive
weight. The relative hypergraph removal lemma
\cite[Theorem~2.12]{CFZ}, by contraposition, gives
\[
             \E_{x\in\mathcal I^k}\prod_j g_j(x)\gg 1.
\]
The diagonal contributes \(O_k((\log P)^k/J)=o(1)\).
Any off-diagonal positive term gives the required
\(\alpha=t-M\sum_i u_i x_i\) and \(\Delta=M\sum_i x_i\), with
\(0<|\Delta|\le kMJ\le P^{1/3}\).

\subsection{The linear forms estimate with a varying modulus}

We include details of the smooth divisor calculation of Tao~\cite{Tao}
and Conlon, Fox and Zhao \cite[Proposition~8.3 and \S\S8--9]{CFZexp}
in this setting. Take two independent copies of each coordinate,
and for each edge type all \(2^{k-1}\) choices of copies on that edge.
We must prove that the expectation of the product of any \(m\)
distinct resulting weights \(\nu_j\) is \(1+o(1)\).
For \(p\nmid M\) all displayed nonzero coefficients are units modulo
\(p\). Any two distinct forms have different supports in the doubled
coordinates, so their linear parts are independent over \(\Z/p\Z\).
One divisibility test costs \(1/p\) and any two or more distinct
ones together cost at most \(1/p^2\). For \(p\mid M\) all forms
are units.

Expand the \(m\) squares. Each of the \(2m\) divisors is at most
\(R\), and their least common multiple is at most \(R^{2m}\).
Replacing the box average by uniform residues modulo this least
common multiple costs \(O_k(R^{2m}/J)\) per tuple, by comparing each
coordinate separately. The total error, including normalization,
is \(O_{k,\chi}(R^{4m}(\log R)^m/J)=o(1)\) since \(m\le k2^{k-1}\).

Write
\[
       \chi(v)=\int_{\mathbb R}\vartheta(s)e^{-(1+is)v}\,ds,
                \qquad z=\frac{1+is}{\log R},
\]
with \(\vartheta\) rapidly decreasing by Fourier inversion of
\(e^v\chi(v)\). In the residue model extend the divisor sums to all
positive integers using the support of \(\chi\), and insert this
identity, with \(z_l,z'_l\) for the two divisors in square \(l\).
The Chinese remainder theorem gives an Euler product. Absolute
values before summation give factors \(1+O_k(p^{-1-1/\log R})\),
so the absolute product is at most a fixed power of \(\log R\)
by the zeta pole. This justifies the interchange and truncation
at \(|s|\le\sqrt{\log R}\) in each variable with error \(o(1)\)
even after normalization.

At \(p\nmid M\) terms involving a single form give
\((-p^{-z_l}-p^{-z'_l}+p^{-z_l-z'_l})/p\) for that form.
All other nonconstant terms together are \(O_k(p^{-2})\).
Thus the factor is
\[
       (1+O_k(p^{-2}))\prod_{l=1}^m
       \frac{(1-p^{-1-z_l})(1-p^{-1-z'_l})}
            {1-p^{-1-z_l-z'_l}} .
\]
The errors multiply to \(1+o(1)\) since every prime through
\(\log\log P\) divides \(M\). At \(p\mid M\) the actual factor is
one. Completing the displayed product to all primes therefore
introduces a multiplier \(D^m(1+o(1))\). To see uniformity, the
logarithmic error in replacing the missing factors by their values
at zero is
\[
       \ll_k (\log R)^{-1/2}\sum_{p\mid M}\frac{\log p}{p}
             \ll_k \frac{1+\log\log(3M)}{\sqrt{\log R}}=o(1).
\]
Split at \(\log(3M)\), using the factorial estimate in
Lemma~\ref{lem:sieve} below the split and \(\sum_{p\mid M}\log p\le\log M\)
above it.

The pole of \(\zeta\) at one now gives for each pair, including
its factor \(D\),
\[
  D\,\frac{\zeta(1+z_l+z'_l)}{\zeta(1+z_l)\zeta(1+z'_l)}
     =(1+o(1))\frac D{\log R}
         \frac{(1+is_l)(1+is'_l)}{2+i(s_l+s'_l)} .
\]
The relative errors are uniform, and the last fraction has polynomial
growth. Its integral against \(\vartheta(s_l)\vartheta(s'_l)\)
is \(c_\chi\). Indeed write the reciprocal denominator as the integral
of \(e^{-(2+i(s_l+s'_l))v}\) over \(v>0\), and differentiate the
Fourier formula in each factor. This cancels the normalization of
every square and proves the required \(1+o(1)\). The proof of
Lemma~\ref{lem:labels} is complete. \(\square\)

\section{Scope and verification}\label{sec:verify}

These results constrain any infinite selection with a rational sum.
They give no explicit exponent for Theorem~\ref{th:main}. A selection
may have frequent changes and odd faces of every order, and the
arguments here do not decide Erd\H{o}s problem~257 for such a selection.

The accompanying verification archive contains a Python program using
only the standard library. From the root of the extracted archive run
\texttt{python3 checks/check.py}. It checks both selections in Section~\ref{sec:start} on
finite prefixes, the box divisibility argument on small arrays and the covering
lemma for all \(65\,812\) Boolean tables in dimensions one through four.
It also checks the two directions of change, projection coincidences,
divisor comparisons with prescribed valuations and distinctness
of the supports of the doubled forms in small dimensions. The limiting estimates and the application of relative removal rely
on the proofs and references above.

On 16 December 2026 another AI model independently audited the
mathematics and exposition of the 20-page draft. It found no proof
gap and reproduced all the finite checks in that draft.

\end{document}